\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}

\usepackage{amsmath,amssymb,mathptmx}
\usepackage[scaled=0.90]{helvet}
\usepackage[letterpaper,textwidth=6.38in,textheight=9.15in,top=0.97in,headheight=14pt,headsep=17pt,footskip=26pt]{geometry}
\usepackage{graphicx,booktabs,array,tabularx,xcolor,caption,fancyhdr}
\usepackage{titlesec,hyperref}
\definecolor{ink}{gray}{0.07}
\definecolor{accent}{gray}{0.12}
\definecolor{muted}{gray}{0.34}
\hypersetup{hidelinks,
 pdftitle={Unlocking Precise Image Editing in Diffusion Models},pdfauthor={Haoyu Qiu},
 pdfsubject={Fine-grained visual review of per-request denoising programs},
 pdfkeywords={PIECE, diffusion models, image editing, Chain of Experiments, fine-grained visual review, inference-time computation}}
\newcommand{\authorLine}{Haoyu Qiu}
\newcommand{\affiliationLine}{Zhejiang University}
\newcommand{\ours}{Selected}
\newcommand{\ce}{C\textsuperscript{3}-Edit}
\newcommand{\native}{Qwen-Image-Edit-2511}
\newcommand{\ar}[1]{{\bfseries #1}}
\titleformat{\section}{\normalfont\fontsize{14.2}{16.5}\selectfont\bfseries}{\thesection}{0.7em}{}
\titleformat{\subsection}{\normalfont\fontsize{11.6}{13.8}\selectfont\bfseries}{\thesubsection}{0.65em}{}
\titleformat{\paragraph}[runin]{\normalfont\itshape}{}{0pt}{}
\titlespacing*{\section}{0pt}{12pt}{6pt}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\titlespacing*{\paragraph}{0pt}{5pt}{0.55em}
\renewcommand{\arraystretch}{1.10}
\newcounter{algorithm}
\newcommand{\algline}[3]{\textcolor{muted}{\scriptsize #1} & \hspace*{#2em}#3\\}
\newcommand{\algword}[1]{\textbf{#1}}
\begin{document}
\thispagestyle{empty}\enlargethispage{7pt}
\begingroup
\centering
{\fontsize{23}{25.5}\selectfont\bfseries Unlocking Precise Image Editing\\in Diffusion Models\par}
\vspace{8pt}
{\large\authorLine\par}
{\small\itshape\affiliationLine\par}
\vspace{6pt}
\definecolor{linkink}{HTML}{143D80}
\definecolor{linkfill}{HTML}{EDF3FC}
\definecolor{linkedge}{HTML}{BDCEE8}
\setlength{\fboxsep}{3pt}
\setlength{\fboxrule}{0.4pt}
\newcommand{\projectlink}[3]{%
  \href{#1}{\fcolorbox{linkedge}{linkfill}{%
    \makebox[#2][c]{\color{linkink}\sffamily\bfseries\fontsize{10.8}{12}\selectfont
      \strut #3\hspace{5pt}\raisebox{.4pt}{\small\ensuremath{\nearrow}}}}}}
\noindent\projectlink{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing}{77pt}{GitHub}%
\hspace{8pt}\projectlink{https://qhy1919810.github.io/Unlocking-Precise-Image-Editing/}{105pt}{Project Page}%
\hspace{8pt}\projectlink{https://huggingface.co/spaces/QHY111/Unlocking-Precise-Image-Editing}{143pt}{Hugging Face Space}\par
\endgroup
\par\vspace{7pt}
\hrule height .5pt
\vspace{7pt}
\noindent\begin{minipage}{\linewidth}
\fontsize{10.45}{12.8}\selectfont
\noindent\textbf{Abstract}\quad
\emph{Can precise visual understanding translate into precise image editing?} To improve an edit, an agent must turn its diagnosis of visual errors into changes to the generation process. We approach image generation as we would a mathematical problem. For an edit, the source image and instruction define the constraints, and each generated image is a candidate solution. In \textbf{PIECE} (\emph{Precise Image Editing through a Chain of Experiments}), a coding agent checks each candidate for missed edits and unintended changes. These fine-grained checks guide the agent as it revises the denoising program and tests it again from the same source image and initial noise. We freeze Qwen-Image-Edit-2511, allow source resampling and prohibit reusing edited previews as inputs or retouching the output. The agent selects one image before independent scoring. PIECE outperforms native inference on 572 of 593 paired requests, averaging \textbf{1.38 additional attempts per request}, including failures and excluding replays. The group-averaged harmonic score rises from 18.62 to 80.43 on 211 VeriEdit-Bench cases, and mean intersection over union rises from 5.93\% to 46.86\% on 382 PaintBench cases. The comparison includes extra computation, changes in encoding resolution and adaptive stopping. In a separate \ce{} evaluation, 47 of 73 selected outputs pass all instruction checks. These results suggest that a fixed inference procedure can understate a frozen model's editing precision. We hypothesize that stronger reasoning agents or more experiments per edit could improve it further.
\end{minipage}
\par\vspace{8pt}
\hrule height .36pt
\par\vspace{9pt}
\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/teaser.pdf}
\captionof{figure}{\textbf{Recoloring, translation and scaling.} Each row shows the input, the native edit and the result of the first program revision. We shorten the requests for display. $H$ is a VeriEdit score on a 0--100 scale. PaintBench IoU averages eleven color tolerances. These examples illustrate successes. Figure~\ref{fig:failures} shows difficult cases.}\label{fig:teaser}
\end{minipage}
\clearpage
\section{Introduction}
A diffusion model can relight an entire scene from a short instruction. Precise editing also demands control over details as small as a single digit. One of our early goals was to turn a street scene from day to night, improve image quality and preserve all visible text. \emph{If the streetlights look right but a digit on a price sign changes, how can an agent correct the digit without disturbing the lighting?}

We approach image generation as we would a mathematical problem. Checking a candidate solution against each equation in a system reveals what to correct and what to preserve. In the street scene, we check the lighting against the instruction and the digits against the source image.

In PIECE, a coding agent uses these checks to decide where and how to revise the denoising program. Each request has its own \emph{Chain of Experiments} (CoE, Figure~\ref{fig:overview}). We hold the source image, initial noise and weights of \native{}~\cite{qwen2511,qwen} fixed across trials.

\paragraph{How a local error guides a revision.}
In Figure~\ref{fig:chain}, the first revision colors three series correctly but leaves stray marks in the margins. The agent keeps the color objective and limits latent updates far from the original ink. A retrospective check flags 396 margin pixels in the first revision and none in the second.

\paragraph{What counts as precise?}
Figure~\ref{fig:teaser}b calls for a shift of 15.23\% of the image width, or 146.208 pixels. The heart's centroid moves 146.000 pixels, just 0.208 pixels short. Yet boundary $F_1$ is only 15.15\% at one-pixel tolerance and a color threshold of 5 (Section~\ref{sec:precision}).

\paragraph{Precision and cost.}
PIECE outscores native inference on 572 of 593 paired requests and improves mean scores in all 42 task groups. One replay per selected program changes each benchmark mean by less than 0.01 points (Section~\ref{sec:replay}). PIECE averages \textbf{1.38 additional attempts per request}, including failures. Costs vary across attempts. One chart revision uses 1,440 local backward passes (Section~\ref{sec:cost}).

We hypothesize that precision may improve with a stronger agent at a fixed trial budget or with more trials for a fixed agent (Section~\ref{sec:reasoning}).

\section{Related work}
\paragraph{Program search with execution feedback.}
AlphaEvolve~\cite{alphaevolve} and PIECE both use execution feedback to guide code revisions. AlphaEvolve samples programs from an evolutionary database, uses language models to propose changes and evaluates the resulting variants for inclusion in the database. It supports multiple metrics and natural language feedback. In PIECE, CoE describes the sequence of experiments for a single edit. We study how local evidence of missed edits or unintended changes guides revisions to the denoising program under fixed initial conditions.

\paragraph{Controlling a generative trajectory.}
SDEdit adds noise to an image and denoises it using a learned prior~\cite{sdedit}. Blended Diffusion imposes spatial constraints during sampling~\cite{blended}. Prompt-to-Prompt and MasaCtrl use attention to preserve correspondence across edits~\cite{p2p,masa}. DragDiffusion optimizes a latent representation to move specified points~\cite{dragdiffusion}.

\paragraph{Programs as editing tools.}
Code as Pixels~\cite{cap} uses visual feedback to revise code and sampling parameters. Its agent can edit pixels in Python and re-encode the edited region. PIECE allows source resampling and changes to conditioning, denoiser activations and latent updates. It prohibits feeding edited previews back into generation or retouching the final output (Section~\ref{sec:method}).

\paragraph{Measuring success.}
VeriEdit-Bench tests edits to structured assets~\cite{veriedit}. PaintBench scores raster operations against deterministic answers~\cite{paintbench}. On complex instructions, \ce{} Agent uses checklists to rank candidates and guide local repairs~\cite{c3edit}. Our agent uses itemized review to plan program revisions (Section~\ref{sec:validator}).

\clearpage
\section{The PIECE method}\label{sec:method}

We use the term \emph{Chain of Experiments} (CoE) to describe how PIECE organizes iterative program search for one editing request. Each experiment runs a denoising program on a frozen editor from the same source image and initial noise. The agent has white-box access to the editor. Between runs, it uses fine-grained visual verification to decide how to revise the program or which result to select.

\subsection{Reference run and search space}

Given a source image \(x\) and instruction \(q\), the first run
(\texttt{B000}) uses the native Qwen-Image-Edit-2511 procedure~\cite{qwen2511,qwen} with the
original instruction. The reference configuration uses a
\(1280\times960\) canvas, classifier-free guidance scale 4, and 28
scheduler updates. We write \(E,D\) for the native image encoder and
decoder, \(z_0=\epsilon\) for the initial noise, and \(S_k\) for the
scheduler update at step \(k\). A reference step has the form
\begin{equation}
   \tilde z_{k+1}=S_k(z_k,v_\theta(z_k,k,E(T_0(x)),c(x,q))),
   \qquad k=0,\ldots,27.
\end{equation}
Here \(T_0\) resizes the source, \(c(x,q)\) encodes the prompt with a resized view of the image, and \(v_\theta\) includes guidance. The reference
run sets \(z_{k+1}=\tilde z_{k+1}\) and returns \(D(z_{28})\).

\paragraph{What can change.}
Each complete attempt runs one 28-step trajectory from the same noise. A program can revise the prompt, transform text and image conditions outside the encoders, modify denoiser activations or the velocity passed to \(S_k\), and write latents between updates. It may differentiate through the decoder. The model weights, encoder internals, variational autoencoder (VAE) and canvas remain fixed.

\paragraph{Permitted uses of pixels.}
The agent may resample the source, derive masks from it and inspect decoded previews. It may backpropagate a color residual into a latent. Apart from source resampling, a program may not construct or modify RGB images for use as generation inputs. In particular, it may not edit a decoded preview and feed it back through the encoder or any other route. After update 28, the output is \(D(z_{28})\). No further latent changes, compositing or retouching are allowed.

The agent can revise code using observations from earlier attempts on the same item. It cannot carry their images, derived visual content or hidden states into a new run. The service checks a declaration and scans code for selected drawing operations. This static screen cannot certify every execution path.

\subsection{Two examples from the selected programs}

In both examples the native program resizes the $1280\times960$ input to $1184\times896$ for image encoding. The revisions encode the full canvas to align the latent and noise grids. Our comparison includes this change in resolution.

\paragraph{Reordering objects in latent space.}
PaintBench item \texttt{paint\_0330} asks for three gray arrows in
decreasing height order while retaining their positions within their
boxes. The selected program (\texttt{B001}) encodes the input into
a \(16\times120\times160\) tensor. It constructs a guide \(g\) by
permuting three \(28\times14\) spatial blocks of the source encoding.
The blocks span columns 38 through 51 and are centered at vertical
coordinates 21, 60, and 99. Their new contents come from the middle,
bottom, and top blocks, respectively. The program supplies \(g\) as
the image condition. After each of the first 27 scheduler updates, it
also moves the latent toward a linear interpolation between \(g\) and
the original noise,
\begin{equation}
 z_{k+1}=0.08\,\tilde z_{k+1}
   +0.92\big[(1-\sigma_{k+1})g+\sigma_{k+1}\epsilon\big],
 \qquad k=0,\ldots,26 ,
\end{equation}
where \(\sigma_{k+1}\) is the next scheduler timestep divided by 1000.
The final update runs without this interpolation. The program thus
specifies both the ordering and much of the spatial arrangement.

In Figure~\ref{fig:morepaired}a the native and selected outputs score 2.54\% and 26.75\% IoU.
The selected output reaches 79.95\% edit accuracy and 97.19\% preservation
accuracy. A narrow edit region makes even a small fraction of errors
outside it consequential for IoU.

\clearpage
\paragraph{Color constraints through the decoder.}
VeriEdit item \texttt{chart\_0003} asks for new colors for three data
series, their legend symbols, and the axis ticks, with the chart layout
and text unchanged. The selected program (\texttt{B002}) uses the
dominant source color channel to identify colored marks and coordinate
ranges to locate ticks. It derives ink coverage from the source and
target colors from the instruction. On the first 27 steps it mixes
the predicted velocity with a velocity pointing toward the noised
source encoding, giving the latter weight \(0.88\). At the final step
it initializes a clean latent estimate
\begin{equation}
 u_0=0.04(z_{27}-\sigma_{27}v_\theta)+0.96E(x).
\end{equation}
It refines this latent by minimizing a sum of local losses through
the frozen decoder. For marked pixels, the loss penalizes deviations
from the desired ink direction and coverage. Elsewhere in the evaluated
regions it penalizes squared deviations from the input. Gradients from
overlapping decoder views update a single shared latent. The program
uses the resulting \(u_{90}\) to set the final velocity to
\((z_{27}-u_{90})/\sigma_{27}\) before the last scheduler update.
The execution record reports 90 iterations over 16 views, totaling
1,440 local decoder evaluations and 1,440 backward passes. A count of
28 scheduler updates therefore leaves out potentially substantial work.

\subsection{How verification guides iterative search}\label{sec:coe}
The agent checks the edit's target, location and extent, then compares the result with the source for unintended changes. Each rerun tests the repair and checks for regressions. The agent sees no reference masks, benchmark answers, private scores or solutions to other requests.

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/overview.pdf}
\captionof{figure}{\textbf{A Chain of Experiments for one edit.} Stray marks in the chart margin prompted a spatial constraint. The agent also changed the color penalty and iteration count (Section~\ref{sec:trace}).}\label{fig:overview}
\end{minipage}
\par\smallskip

\paragraph{Scope of verification.}
On 593 paired requests the agent could select the native output or any reviewed revision. The limit of 100 extra attempts included failures. We replayed each selected program once and scored the native and selected images even if the replay differed. Later guidance allowed stopping when no material defect was visible at normal size (Figure~\ref{fig:failures}b). The 51 later \ce{} cases used a fixed checklist per request (Algorithm~\ref{alg:review}).

\paragraph{Run records.}
The paired runs used \texttt{gpt-6.3-astra} at high reasoning effort. All 593 native runs, 790 valid revisions and 593 replays report seed 1216, 28 updates and a common noise digest per case. The agent retained \texttt{B000} in 3 VeriEdit and 9 PaintBench cases. After trimming outer whitespace, the selected \texttt{prompt} differed from the original in 99 and 28 cases, respectively. This comparison excludes changes made only during encoding. Scoring uses the original instruction.

We verified the code digests of all 581 selected revisions. We found calls to \texttt{autograd.grad} or \texttt{backward} in 153 of 208 VeriEdit and 177 of 373 PaintBench programs. A call in the code does not establish that the branch ran. The chart example above has execution records.

\clearpage
\subsection{How the program enforces itemized review}\label{sec:validator}
For the 51 later \ce{} requests, the agent translates each instruction into visual requirements and keeps them fixed across runs. In the market scene, the agent checks the glass appearance of a spire separately from its outline. Figure~\ref{fig:verification} in Appendix~\ref{app:spire} shows how these checks guided a revision.

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\refstepcounter{algorithm}\label{alg:review}
\hrule height .8pt\relax
\vspace{5pt}
{\bfseries Algorithm \thealgorithm. Chain of Experiments with fine-grained verification\par}
\small
\noindent\textbf{Input}\quad Source $x$, instruction $q$, initial noise $\epsilon$ and native program $P_0$.\\
\textbf{Output}\quad One locked choice of a reviewed image and its program.
\par\vspace{3pt}\hrule height .4pt\relax\vspace{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}r@{\hskip 1em}>{\raggedright\arraybackslash}X@{}}
\algline{1}{0}{Fix the requirements $R$ for $(x,q)$. Set the attempt index $n\gets 0$ and reviewed set $V\gets\varnothing$.}
\algline{2}{0}{\algword{loop}}
\algline{3}{1.2}{Run $P_n$ from $x$ and $\epsilon$ with the editor frozen.}
\algline{4}{1.2}{\algword{if} the run yields a valid image $y_n$ \algword{then}}
\algline{5}{2.4}{\algword{for each} $r\in R$ \algword{do}}
\algline{6}{3.6}{Compare $y_n$ with $x$ and $q$. Log a status (pass, fail or uncertain), evidence and a doubt flag.}
\algline{7}{3.6}{\algword{if} uncertain or flagged \algword{then} inspect matching crops and record the observation.}
\algline{8}{2.4}{Record preservation, global consistency, regressions and any critical error.}
\algline{9}{2.4}{Validate the receipt and review record. Set $V\gets V\cup\{n\}$.}
\algline{10}{1.2}{\algword{else} log the failed attempt. A valid native run is required to start the search.}
\algline{11}{1.2}{The agent proposes to continue or to select $k\in V$. At $n=100$ it must select.}
\algline{12}{1.2}{\algword{if} selecting $k$ \algword{then}}
\algline{13}{2.4}{Check the declared unresolved items against $U_k$ and validate the stopping reason.}
\algline{14}{2.4}{Lock the choice and \algword{return} $(y_k,P_k)$.}
\algline{15}{1.2}{Check earlier reviews, the remaining budget and any required reason to continue.}
\algline{16}{1.2}{Use the review evidence to choose a defect to address and identify what to preserve.}
\algline{17}{1.2}{Revise the denoising program accordingly to obtain $P_{n+1}$. Increment $n$ and return to line 3.}
\end{tabularx}
\par\vspace{4pt}\hrule height .8pt
\end{minipage}

\paragraph{What the validator can check.}
The agent judges each image. The \href{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing/blob/eb947e832236afda27a0a0ad62b6ff33cc47fc6b/inference/runtime/review.py}{offline validator} checks that the run identifiers and SHA-256 image digest match the receipt and that each review covers exactly $R$. Missing evidence blocks further attempts and selection. The validator cannot assess visual correctness or determine whether a proposed change will repair the defect (Section~\ref{sec:agreement}).

\paragraph{What a pass count leaves out.}
In the market scene (Table~\ref{tab:market}), \texttt{B016} and \texttt{B034} each passed 18 of 20 checks. In \texttt{B016} the glass material was uncertain, so line 7 required closer inspection of the spire. In \texttt{B034} the agent saw a gap in the support for a horn. Both images lost background detail. The item records distinguish the affected regions even when the totals agree. A doubt flag also triggers inspection and keeps a nominal pass unresolved.

\paragraph{How a decision is checked.}
For a proposed selection $k$, let $s_{kr}$ and $d_{kr}$ denote the status and doubt flag for requirement $r$. The agent must list exactly the following unresolved items.
\[
 U_k=\{r\in R\mid s_{kr}\ne\mathrm{pass}\ \text{or}\ d_{kr}=\mathrm{true}\}.
\]
The agent can declare completion if $U_k$ is empty and it reports no critical error. Otherwise it must justify stopping under the attempt rules in Appendix~\ref{app:complex}. It may choose any reviewed candidate, including the native image. Pass counts alone do not determine the choice.

\paragraph{What gets locked.}
The \href{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing/blob/eb947e832236afda27a0a0ad62b6ff33cc47fc6b/inference/study.py}{local driver for item 1187} locks a reviewed choice and blocks further trials. It numbers completed runs only. The original service counted failed submissions against the budget. Independent scoring followed selection.

\clearpage
\subsection{How a preservation check changes the next program}\label{sec:trace}
In \texttt{chart\_0003}, the agent needs to recolor three series, their legend symbols and the tick marks. The first revision gets the colors right. Comparing the result with the source reveals a second problem in the white margins.

\begin{center}
\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/chain.pdf}
\captionof{figure}{\textbf{A defect outside the requested edit.} Each lower panel enlarges the box at the upper right of the corresponding chart. The agent noticed stray marks after the first revision. The counts below the panels compare the full margins, including padding, using the same threshold. They are separate from the benchmark score.}\label{fig:chain}
\end{minipage}
\end{center}

\paragraph{From a color error to a local loss.}
The native run (\texttt{B000}) changes legend text and axis labels and assigns the same color to two series. The agent locates the intended marks in the source and writes a local color loss. The first revision (\texttt{B001}) performs 64 gradient iterations over 16 decoder views before the final scheduler update.

\paragraph{From a preservation error to a spatial constraint.}
The agent finds the intended colors on all three series and 14 tick marks, but sees stray marks near $(1210,264)$ and along other edges. The new evidence concerns \emph{where} the program can change the image. In \texttt{B002} the agent retains the color objective and introduces a spatial weight $w$ by pooling ink coverage in the source. After each inner optimization step the program replaces the proposed latent $\hat u$ by
\[
    u \gets w\odot\hat u + (1-w)\odot u_0 .
\]
Here $u_0$ is the estimate before optimization and $\odot$ denotes elementwise multiplication. Where $w=0$, the program restores $u_0$. Where $w=1$, it keeps the full update. This lets the program adjust ink colors while limiting changes far from the marks.

\paragraph{Checking the repair.}
The agent reruns the program from the same source and noise. Before selection, a script checks the 551,520 margin pixels where $x<90$, $x\ge1110$, $y<132$ or $y>795$ on the $1280\times960$ canvas. No channel falls below 230 in \texttt{B002}. Applying the same test retrospectively to \texttt{B001} flags 396 pixels. The visual observation prompted the revision before this count was available. The selected \texttt{B002} scores 83.97 on $H$, up from 0 for \texttt{B000}. The agent also strengthened the color penalty and increased the iteration count to 90, so the effect of the spatial constraint alone remains unknown.

\paragraph{Testing diagnosis and prediction separately.}
A future test could ask an agent to locate unintended changes given the source, instruction and edit. Given two programs, it could then predict which would better protect the margin while preserving the new colors. Running both from the same noise would test that prediction independently of the agent's ability to write a repair.

\clearpage
\section{Experimental design}\label{sec:eval}
\subsection{Which cases enter the comparison?}
We froze the scores at 13:40:20 on 1 January 2027 (UTC+8). The latest reports were issued at 13:25:58 for VeriEdit, 13:34:56 for PaintBench and 12:25:50 for \ce{}. The unit is an input--instruction pair. The primary comparison covers 593 scored pairs after excluding development pilots and separate diagnostics. Including pilots gives 621 pairs, with $H$ rising from 18.26 to 80.09 and mIoU from 5.86\% to 47.08\%.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Sample accounting.} The first two rows have paired scores. The final row has only selected-output scores. Its 73 cases include early exploratory runs.}\label{tab:counts}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrl@{}}
\toprule
Benchmark & Pool & Scored & Analyzed & Coverage in the analysis\\
\midrule
VeriEdit-Bench & 1,740 & 219 & 211 & 107 assets, 22 operation cells\\
PaintBench main & 1,920 & 402 & 382 & 20 tasks, 18--20 cases each\\
\ce{} & 1,300 & 73 & 73 & 40 Hard, 33 Extreme\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\paragraph{VeriEdit-Bench.}
The schedule places one case from each of 22 asset-type and operation combinations in each early batch. The 211 pairs exclude eight pilots and share no source assets with them. Of the first 198 scheduled cases in nine batches, 194 had scores. Batch ten contributed 17 more. Each asset may appear under multiple instructions, so we retain its identifier for sensitivity analysis.

\paragraph{PaintBench.}
The main track spans 20 tasks. We exclude 20 pilots and the separate diagnostic track (19 scored out of 96) from the main comparison. The first 19 new batches yielded 376 scores out of 380 scheduled cases. Batch 20 contributed 6 more. We match each local run to its task and problem identifier.

\paragraph{Incomplete observations.}
Some earlier cases were interrupted or lacked verified scores at the cutoff. We neither score them as zero nor replace them. Completion time can depend on difficulty. We therefore report the uninterrupted prefix of fully scored batches separately and avoid extrapolating to the unfinished benchmarks.

\subsection{Primary metrics}
\paragraph{VeriEdit.}
Before running the scorer, we remove canvas padding and resize each output to its original dimensions using Lanczos resampling. The evaluator returns edit fidelity, preservation, localization and magnitude on a 0--100 scale~\cite{veriedit}. If any component is zero, $H=0$. Otherwise $H$ is their harmonic mean. We average $H$ within each asset-type and operation cell, stripping operation variant suffixes, then average the 22 cell means equally. We use the same cell weights for the four components in Table~\ref{tab:axes}. The \href{https://github.com/flare200020/VeriEdit-Bench/blob/main/score.py}{official scorer} averages each component over individual cases.

\paragraph{PaintBench.}
We remove input padding and use the evaluator's nearest-neighbor resize and center crop to place the output $O$ on the answer grid~\cite{paintbench}. Let $M$ contain the pixels where reference $A$ and source $I$ differ in RGB, and $C_t$ the pixels where the CIE76 distance between $O$ and $A$ is at most $t$. The evaluator uses
\begin{equation}
   J_t=\frac{|M\cap C_t|}{|M|+|M^c\setminus C_t|}.
   \label{eq:iou}
\end{equation}
Edit and preservation accuracy are the fractions of correct pixels inside and outside $M$. The scorer assigns one to ratios with an empty denominator. We average each metric over integer $t$ from 0 to 10, then over cases within each task, then equally over tasks. We express the resulting mIoU as a percentage.

\clearpage
\section{Edit fidelity and preservation on paired inputs}\label{sec:results}
Across the two subsets, the selected image outscores the native edit in 572 pairs, ties in 20 and scores lower in one (Table~\ref{tab:primary}). The mean gain is positive in all 22 VeriEdit cells and all 20 PaintBench tasks (Appendix~\ref{app:groups}). Section~\ref{sec:external} gives the published full-benchmark scores for context.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Primary scores on non-pilot pairs.} Each benchmark's first row contains the two disjoint subsets below it. We count wins, ties and losses per case at recorded precision. We compute gains before rounding the group averages for display.}\label{tab:primary}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Subset & Cases & Native & \ours & Gain & W / T / L\\
\midrule
\textbf{VeriEdit} ($H$) & 211 & 18.62 & \ar{80.43} & +61.81 & 202 / 8 / 1\\
\quad Complete batches 1--3 & 66 & 20.36 & 83.01 & +62.65 & 65 / 1 / 0\\
\quad Scored cases in 4--10 & 145 & 17.84 & 79.13 & +61.29 & 137 / 7 / 1\\
\addlinespace[3pt]
\textbf{PaintBench} (mIoU, \%) & 382 & 5.93 & \ar{46.86} & +40.93 & 370 / 12 / 0\\
\quad Complete batches 1--6 & 120 & 5.28 & 46.00 & +40.72 & 115 / 5 / 0\\
\quad Scored cases in 7--20 & 262 & 6.23 & 47.27 & +41.04 & 255 / 7 / 0\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\subsection{Does preservation improve alongside edit accuracy?}
\paragraph{VeriEdit.}
Edit fidelity rises from 15.91 to 75.82 and preservation from 85.66 to 97.47 (Table~\ref{tab:axes}). A zero on any component sets $H$ to zero. The number of zero scores falls from 98 to 6. On SVG recoloring, $H$ rises from 0.07 to 98.39. On web text replacement it rises from 48.98 to 63.12. The only loss, \texttt{web\_0328}, requires changes to corner radii with specific exceptions. Preservation rises from 94.57 to 97.82, but fidelity falls to zero, taking $H$ from 10.85 to zero.

\paragraph{PaintBench.}
Edit accuracy rises from 22.41\% to 84.16\% and preservation accuracy from 68.10\% to 91.82\%. Even a small error rate on a large background can add many pixels to the denominator in Eq.~\eqref{eq:iou}. This helps explain why mIoU reaches 46.86\%. The selected output averages 74.23\% IoU on cropping, 19.03\% on counting and 29.28\% on ordering.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Component means.} For VeriEdit, we weight all 22 cells equally to match $H$. The default component scores give each case equal weight. PaintBench accuracy averages over color thresholds and tasks.}\label{tab:axes}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Benchmark & Component & Native & \ours & Gain\\
\midrule
VeriEdit & Edit fidelity & 15.91 & 75.82 & +59.91\\
& Preservation & 85.66 & 97.47 & +11.81\\
& Localization & 44.06 & 78.29 & +34.23\\
& Magnitude & 72.39 & 95.10 & +22.71\\
\addlinespace[3pt]
PaintBench & Edit accuracy (\%) & 22.41 & 84.16 & +61.75\\
& Preservation accuracy (\%) & 68.10 & 91.82 & +23.72\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\subsection{Sensitivity to sample composition}
Removing all requests for one VeriEdit asset at a time yields gains of 61.25 to 62.18 points over 107 deletions. Leaving out one PaintBench pair at a time yields gains of 40.79 to 41.06 points. These ranges describe sensitivity to individual observations. They cannot quantify selection effects from unfinished cases or variation across seeds.

\clearpage
\section{Geometry, color and boundary accuracy}\label{sec:precision}

\subsection{Placement on the native grid}
We chose the examples and color masks after viewing the images (Appendix~\ref{app:details}). The program rounds the requested shift of $0.1523\times960=146.208$ pixels to 146. The heart's centroid moves 146.000 pixels (Figure~\ref{fig:teaser}b). The triangle spans 92 columns for a target of $0.47\times197=92.59$ (Figure~\ref{fig:teaser}c). Neither measurement describes the full boundary.

\subsection{Color and boundary agreement on the benchmark grid}
For exact IoU we require identical RGB values in $C_t$ in Eq.~\eqref{eq:iou}. For boundary $F_1$, a pixel in the output or reference counts as changed if its CIE76 distance from the source exceeds $\tau$. We omit empty reference boundaries. A changed pixel is on the inner boundary if any of its eight neighbors is unchanged or outside the image. Precision is the fraction of predicted boundary pixels within Chebyshev distance $r$ of a reference boundary pixel. Recall reverses the roles. We take their harmonic mean, or zero if no pixels match. Matches may be many-to-one and cover the whole image.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Post hoc diagnostics (\%).} We average within tasks and then weight tasks equally. Three inputs equal their answers. We include them in the primary score and preservation analysis and use the other 379 for metrics that require a nonempty edit.}\label{tab:px}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Diagnostic & Cases & Native & \ours & Gain\\
\midrule
Exact RGB inside reference edit & 379 & 4.08 & \ar{27.86} & +23.77\\
Exact RGB outside reference edit & 382 & 16.72 & 33.40 & +16.68\\
IoU with exact RGB matching & 379 & 0.72 & 3.67 & +2.95\\
\addlinespace[3pt]
Boundary $F_1$, $\tau=5$, exact location & 379 & 8.76 & 19.49 & +10.73\\
Boundary $F_1$, $\tau=5$, within 1 px & 379 & 13.84 & \ar{28.78} & +14.93\\
Boundary $F_1$, $\tau=2$, within 1 px & 379 & 8.43 & 18.75 & +10.32\\
Boundary $F_1$, $\tau=10$, within 1 px & 379 & 16.14 & 38.36 & +22.21\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}
At $\tau=5$, $r=1$, boundary $F_1$ rises in 346 pairs, ties in nine and falls in 24. The mean rises in all 20 tasks. Only 65 selected and 18 native outputs exceed 50\%. Neither method exactly reproduces a target raster. Figure~\ref{fig:boundary} shows how boundary agreement varies at similar IoU.

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/boundary.pdf}
\captionof{figure}{\textbf{Boundary agreement at different edit scores.} Each point is one selected output. The horizontal axis averages IoU over eleven color tolerances. The 50\% split is descriptive. The heart's centroid moves by the rounded target distance, yet its boundary $F_1$ is 15.15\%.}\label{fig:boundary}
\end{minipage}\par

\clearpage
\section{What visual review catches and misses}
\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/failures.pdf}
\captionof{figure}{\textbf{Visually plausible results with low scores.} (a) The revised chart removes unwanted vertical gridlines. Its preservation score is 96.72 but edit fidelity is only 5.11. (b) The agent accepts the native output. The missing dot appears, yet the dots darken and only 66.64\% of preservation pixels pass on average.}\label{fig:failures}
\end{minipage}

\paragraph{A local fix can hide a global error.}
In Figure~\ref{fig:failures}b, the agent accepts the restored dot. Small color shifts elsewhere are hard to see at normal size but affect thousands of pixels and lower IoU.

\subsection{Do all requested changes hold at once?}
An independent automated evaluator scored 73 selected \ce{} outputs~\cite{c3edit}. The native images lack independent scores, so we cannot estimate paired gains from the review checklists. The evaluator used Gemini 3.8 Flash for grounding, SAM 2 for segmentation and Gemini 3.1 Pro Preview for instruction and attribute judgments. Instruction satisfaction rate (ISR) averages the fraction of checks passed per case. Strict instruction accuracy (SIA) requires all checks to pass. Target attribute preservation (TAP) uses a 1--5 scale. On the 35 applicable images, mean non-target PSNR is 26.98 dB and SSIM is 0.8580.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{\ce{} selected outputs only.} Of 74 sealed outputs, 73 had scores and one awaited scoring or verification. Two other cases closed after technical failures.}\label{tab:c3}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Difficulty & Cases & ISR (\%) & All instructions passed & SIA (\%) & TAP\\
\midrule
Hard & 40 & 92.12 & 29 & 72.50 & 3.83\\
Extreme & 33 & 92.14 & 18 & 54.55 & 3.67\\
Hard + Extreme & 73 & 92.13 & 47 & 64.38 & 3.75\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\subsection{When does self-review agree with independent scoring?}\label{sec:agreement}
For the 51 requests with itemized review, the agent recorded 15,976 judgments. Independent scoring accepted all instructions in 13 of 19 edits marked complete and 20 of 32 with unresolved issues. The criteria differ. For item 1187, the agent reported lost background detail even though all seven instructions passed. On item 1074, it marked all 20 checks as satisfied, yet the evaluator could not find a requested boat. Appendix~\ref{app:complex} gives the stopping rules. Table~\ref{tab:casechecks} shows seven examples, including public example 688. Table~\ref{tab:c3pub} gives published scores.

\clearpage
\section{Published benchmark results in context}\label{sec:external}
The published scores cover larger pools and cannot establish a ranking for our subsets. PaintBench targets models that output pixels natively~\cite{paintbench}. We use its tasks and metrics outside that scope to evaluate an agent that revises inference code. Table~\ref{tab:primary} compares each selection with our native run on the same input.

\subsection{Structured assets and raster edits}
\noindent\begin{minipage}{\linewidth}
\captionof{table}{\textbf{VeriEdit-Bench.} Wang et al.~\cite{veriedit}, \href{https://arxiv.org/pdf/2610.04381v1\#page=14}{Table 3}. The primary $H$ weights 22 cells equally. The last column gives every case equal weight instead. Both columns average per-case harmonic scores.}\label{tab:vepub}
\centering\small\renewcommand{\arraystretch}{1.02}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
System & Cell-mean $H$ & Case-mean $H$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Published results, 1,740 cases from 153 assets}}\\
GPT-Image-2 & 47.13 & 44.90\\
FireRed-Edit & 21.85 & 17.76\\
Qwen-Image-Edit-2511 & 20.47 & 16.29\\
Qwen-Image-Edit & 16.26 & 11.49\\
FLUX.2-dev & 13.11 & 11.34\\
BAGEL & 10.81 & 9.09\\
Step1X-Edit & 9.78 & 7.31\\
FLUX.1-Kontext & 8.78 & 5.73\\
FLUX.2-klein & 8.42 & 7.02\\
OmniGen2 & 7.32 & 6.12\\
InstructPix2Pix & 3.83 & 3.66\\
\midrule\multicolumn{3}{@{}l}{\emph{This study, 211 cases from 107 assets}}\\
Native Qwen-2511 & 18.62 & 19.22\\
Our procedure & 80.43 & 80.54\\
\bottomrule
\end{tabular*}
\end{minipage}

\smallskip
\noindent\begin{minipage}{\linewidth}
\captionof{table}{\textbf{PaintBench main track, mIoU (\%).} Xu et al.~\cite{paintbench}, \href{https://arxiv.org/pdf/2606.00188v1\#page=9}{Table 1}. Each category weights five tasks equally. The last column averages 20 tasks. The 96 preservation diagnostics are separate.}\label{tab:pbpub}
\centering\small\renewcommand{\arraystretch}{1.02}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
System & Geometric & Structural & Color & Symbolic & Overall\\
\midrule
\multicolumn{6}{@{}l}{\emph{Published results, 1,920 cases across 20 tasks}}\\
Nano-Banana-2 & 6.1 & 22.7 & 17.2 & 22.6 & 17.1\\
GPT-Image-2 & 11.1 & 24.5 & 13.8 & 15.9 & 16.3\\
Nano-Banana-1 & 6.2 & 14.0 & 6.4 & 18.0 & 11.1\\
Qwen-Image-Edit-2511 & 3.4 & 10.3 & 5.4 & 7.7 & 6.7\\
BAGEL & 2.4 & 10.0 & 2.6 & 5.1 & 5.0\\
FLUX.2-dev & 3.3 & 8.2 & 2.7 & 4.1 & 4.6\\
FLUX.1-Kontext-dev & 2.4 & 7.9 & 1.6 & 3.6 & 3.9\\
LongCat-Image-Edit & 2.2 & 7.1 & 1.8 & 3.5 & 3.6\\
FLUX.2-klein-9B & 1.4 & 7.2 & 2.4 & 3.2 & 3.5\\
HunyuanImage-3.0 & 0.1 & 0.8 & 0.2 & 0.3 & 0.4\\
InstructPix2Pix & 0.0 & 0.9 & 0.2 & 0.1 & 0.3\\
\midrule\multicolumn{6}{@{}l}{\emph{This study, 382 cases across the same 20 tasks}}\\
Native Qwen-2511 & 2.79 & 10.80 & 6.71 & 3.42 & 5.93\\
Our procedure & 44.51 & 57.09 & 48.79 & 37.06 & 46.86\\
\bottomrule
\end{tabular*}
\end{minipage}

\paragraph{The same checkpoint under different conditions.}
The published \native{} runs use 40 steps and seed 42 on VeriEdit~\cite[App.~B.4]{veriedit} and 50 steps on PaintBench~\cite[Table~9]{paintbench}. Our native runs use 28 steps and seed 1216. On symbolic tasks, published Qwen reaches 7.7\% mIoU, while our native subset yields 3.42\%. On structural tasks the corresponding values are 10.3\% and 10.80\%. The direction changes across categories, so a single adjustment to the overall score would be misleading.

\clearpage
\subsection{Complex edits by difficulty}
The \ce{} benchmark contains 183 Easy, 448 Medium, 384 Hard and 285 Extreme tasks. Our evaluation covers 40 Hard and 33 Extreme tasks. Table~\ref{tab:c3pub} reports the two difficulty levels in our sample. The published scores cover larger pools and may include different items.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{\ce{} results by difficulty.} Zhang et al.~\cite{c3edit}, \href{https://arxiv.org/pdf/2612.16893v1\#page=8}{Table 2} and \href{https://arxiv.org/pdf/2612.16893v1\#page=9}{Table 3}. ISR and SIA are percentages. TAP uses a 1--5 scale. The published rows follow the paper's closed-source, open-source and agent groups. Pool sizes describe the benchmark, and valid counts can vary by metric and system.}\label{tab:c3pub}
\centering\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
& \multicolumn{3}{c}{Hard} & \multicolumn{3}{c}{Extreme}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
System & ISR & SIA & TAP & ISR & SIA & TAP\\
\midrule
\multicolumn{7}{@{}l}{\emph{Published results, 384 Hard and 285 Extreme tasks in the benchmark}}\\
GPT Image 2 & 87.80 & 54.45 & 3.05 & 87.28 & 41.38 & 2.80\\
Nano Banana 2 & 83.32 & 39.32 & 3.16 & 81.50 & 26.32 & 3.02\\
Nano Banana Pro & 81.38 & 38.80 & 3.33 & 81.06 & 24.39 & 3.33\\
Qwen-Image-3.0 & 80.30 & 35.94 & 3.32 & 80.74 & 21.05 & 3.22\\
GPT Image 1.5 & 79.38 & 35.77 & 2.30 & 73.82 & 15.14 & 1.95\\
Seedream 5.0 Lite & 75.24 & 22.92 & 3.30 & 72.24 & 11.93 & 3.02\\
HunyuanImage-3.5 & 74.53 & 21.09 & 3.73 & 69.76 & 7.72 & 3.72\\
\addlinespace[4pt]
HunyuanImage-3.0 & 78.50 & 29.43 & 2.89 & 73.56 & 11.23 & 2.72\\
JoyAI-Image-Edit & 69.81 & 17.71 & 2.78 & 68.97 & 6.67 & 2.52\\
Qwen-Image-2.1 & 69.25 & 15.36 & 3.13 & 72.70 & 8.42 & 2.92\\
SenseNova-U1 & 66.92 & 13.02 & 2.26 & 67.16 & 5.61 & 2.08\\
Boogu-Image-0.1-Edit & 69.07 & 18.49 & 2.75 & 70.66 & 10.53 & 2.48\\
FireRed-Image-Edit-1.0 & 67.15 & 15.36 & 2.90 & 67.15 & 7.37 & 2.72\\
Qwen-Image-Edit-2511 & 65.76 & 12.24 & 2.74 & 65.33 & 6.32 & 2.69\\
FLUX.2 [dev] & 60.83 & 8.59 & 2.47 & 63.18 & 3.16 & 2.00\\
LongCat-Image-Edit & 61.17 & 8.07 & 2.78 & 59.95 & 2.11 & 2.58\\
Step1X-Edit & 33.28 & 0.52 & 2.96 & 30.27 & 0.00 & 2.75\\
\addlinespace[4pt]
\ce{} Agent & 83.99 & 41.25 & 3.49 & 81.74 & 23.94 & 3.37\\
RISE-Agent & 69.60 & 15.89 & 2.78 & 64.34 & 3.51 & 2.50\\
IMAGAgent & 60.83 & 8.36 & 1.89 & 48.03 & 0.00 & 1.68\\
EditThinker & 32.90 & 0.52 & 2.29 & 30.75 & 0.00 & 2.03\\
\midrule\multicolumn{7}{@{}l}{\emph{This study, 40 Hard and 33 Extreme cases only}}\\
Our procedure & 92.12 & 72.50 & 3.83 & 92.14 & 54.55 & 3.67\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\paragraph{What the difficulty breakdown tells us.}
Mean instruction satisfaction is close to 92\% in both tiers of our sample. However, 11 of 40 Hard cases and 15 of 33 Extreme cases miss at least one instruction. One changed outcome would move strict accuracy by 2.50 or 3.03 percentage points, respectively. The published GPT Image 2 results show a similar distinction between the two metrics. ISR changes from 87.80\% to 87.28\%, while strict accuracy falls from 54.45\% to 41.38\%.

\paragraph{Sample coverage.}
The pooled SIA of 64.38\% in Table~\ref{tab:c3} covers the 73 Hard and Extreme images evaluated here. A direct comparison with published systems would require the same items, generation budgets and evaluation protocol.

\clearpage
\section{Compute and reproducibility}\label{sec:cost}
The agent made 816 attempts beyond the 593 native runs (1.38 per request, 2.38 including the native run). These counts include failed attempts and exclude verification replays. Both benchmarks have a median of one extra attempt. The maxima are five on VeriEdit and six on PaintBench. Computation varies across attempts. One chart revision alone uses 1,440 local backward passes (Section~\ref{sec:method}).

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Search attempts and recorded time.} Per-request totals and images include the native run. Hours sum recorded wall times across devices, excluding agent work and queuing.}\label{tab:time}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Sample & Requests & Extra attempts & Mean extra & Mean total & Mean images\\
\midrule
VeriEdit & 211 & 352 & 1.67 & 2.67 & 2.58\\
PaintBench & 382 & 464 & 1.21 & 2.21 & 2.20\\
\textbf{Paired subsets} & \textbf{593} & \textbf{816} & \textbf{1.38} & \textbf{2.38} & \textbf{2.33}\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Benchmark & Timed extra attempts & Native (h) & Extra (h) & Replay (h)\\
\midrule
VeriEdit & 331 & 15.05 & 50.05 & 29.55\\
PaintBench & 455 & 25.89 & 29.10 & 26.28\\
\bottomrule
\end{tabular*}
\end{minipage}\par\smallskip

Two recovered VeriEdit images add 3.76 hours to the 50.05 hours in Table~\ref{tab:time}. Summing the unrounded durations gives 53.81 extra hours. Two PaintBench revisions and one replay lack durations. These sums exclude untimed runs and cannot be read as GPU-hours or latency.

\subsection{How much changes on a cold replay?}\label{sec:replay}
We compared each selected image with the single archived replay of its program. The agent made no new choice. We checked the files against the stored digests, then compared 8-bit RGB values on the full $1280\times960$ canvas before any evaluation crop. For each pair we averaged the absolute channel difference over all pixels and channels. We assigned identical files their original scores and rescored the remaining 369 replays using the benchmark preprocessing in Section~\ref{sec:eval}.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Replay of the 593 selected programs.} The two score rows use the same group weights as Table~\ref{tab:primary}. Absolute changes give equal weight to each case. RGB error is in intensity units on a 0--255 scale. Score changes are in $H$ points or IoU percentage points.}\label{tab:replay}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Measure & VeriEdit-Bench & PaintBench\\
\midrule
Identical PNG files & 56 / 211 & 168 / 382\\
Identical RGB arrays & 56 / 211 & 168 / 382\\
Mean absolute RGB error & 0.086 & 0.047\\
\addlinespace[3pt]
Original selected score & 80.431 & 46.860\\
Replay score & 80.439 & 46.852\\
\addlinespace[3pt]
Mean absolute score change & 0.061 & 0.035\\
Largest absolute score change & 2.210 & 1.051\\
Cases changing by more than one point & 2 / 211 & 1 / 382\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

All 369 file mismatches also involved pixel differences. The aggregate score changed by less than 0.01 points on either benchmark. Individual cases varied more. The largest changes were $+2.210$ on \texttt{svg\_0039} and $-1.051$ on \texttt{paint\_0237}. Table~\ref{tab:primary} retains the original selections throughout.

This check measures the stability of a fixed program under one repeat execution. It leaves open how often a fresh agent would write a similar program or select an equally effective edit.

\clearpage
\section{Limitations}
\paragraph{Verification reliability.}
In itemized reviews, the validator checks that every requirement has a verdict. It cannot tell whether the agent judged the image correctly. On \ce{} item 1074, the agent marked all 20 checks as satisfied, yet the independent evaluator could not locate the requested boat (Section~\ref{sec:agreement}).

\paragraph{Generalization.}
We evaluated PIECE with one base model and one primary coding agent. The gains may depend on how well this agent locates errors or how this editor responds to latent updates. To test transfer, we would vary the agent and the editor separately on the same requests with matched budgets.

\section{Discussion and conclusion}
With \native{} frozen, PIECE outscored native inference in 572 of 593 pairs, improving both fidelity and preservation on average.

Exact RGB agreement within 379 nonempty PaintBench edits reached 27.86\%. In Figure~\ref{fig:teaser}b, the heart moved by the rounded target distance, yet boundary $F_1$ was 15.15\% at $\tau=5$ within one pixel.

\subsection{Two Scaling Hypotheses for Precise Image Editing}\label{sec:reasoning}
How far can reasoning and experimentation improve a frozen editor $M$? Write expected precision as $P=f(I,B,D\mid M)$, where $I$ denotes agent reasoning ability, $D$ task difficulty and $B$ the cap on extra CoE attempts. Each completed run in our paired study uses 28 denoising steps.

\paragraph{Intelligence scaling.}
At fixed $B$ and matched reasoning and generation budgets, a stronger agent may edit more precisely without changing model weights. For the street scene, it might spot a changed price and predict how to preserve the digits while improving image quality and relighting the street at night.

\paragraph{Experimental scaling.}
For a fixed agent, raising $B$ may improve precision until gains plateau. Harder edits may require more trials to reach a target score. A stronger agent might reach it in fewer trials, so better reasoning could partly offset a smaller budget.

\paragraph{Testing the hypotheses.}
Extra attempts averaged 1.21 on PaintBench, 1.67 on VeriEdit and 18.51 on \mbox{\ce{}} (Table~\ref{tab:time}, Appendix~\ref{app:complex}). Scoring and stopping rules differ, so these counts cannot establish a scaling law. Vary agent and budget independently on identical inputs with fixed noise and selection rules. Compare scores and trials to a preset target by difficulty. Give each diagnosis to the same coding agent. Test prior experience separately using programs from disjoint tasks and count retrieval costs.

\subsection{From precise editing to visual simulation}\label{sec:simulation}
Our synthetic tasks pair scene changes with image quality enhancement (Figures~\ref{fig:simulation} and~\ref{fig:gallery}). Which effects does the program specify, and which must the model infer?

\paragraph{Flight and camera motion.}
For the airplane, \href{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing/blob/eb947e832236afda27a0a0ad62b6ff33cc47fc6b/inference/scenes/cockpit/AM103/program.py}{\texttt{AM103}} adjusts the view and instruments for a net $10^\circ$ right bank and $5^\circ$ pitch up. The helicopter \href{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing/blob/eb947e832236afda27a0a0ad62b6ff33cc47fc6b/inference/scenes/helicopter/AN182/request.json}{inference prompt} specifies a $20^\circ$ left bank and its visual consequences. \href{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing/blob/eb947e832236afda27a0a0ad62b6ff33cc47fc6b/inference/scenes/helicopter/AN182/program.py}{\texttt{AN182}} reprojects roads and buildings on approximate planes, applies roll and updates the attitude display separately. This frame cannot establish that the model inferred flight dynamics.

\paragraph{Mechanical motion, water and light.}
The orrery specifies half a turn for Venus per quarter turn of Earth. \href{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing/blob/eb947e832236afda27a0a0ad62b6ff33cc47fc6b/inference/scenes/orrery/AP102/program.py}{\texttt{AP102}} relocates planets and supports. For the tsunami, \href{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing/blob/eb947e832236afda27a0a0ad62b6ff33cc47fc6b/inference/scenes/wave/AO117/program.py}{\texttt{AO117}} weights updates along the road and flood front. The hangar and street requests specify reflections and unlit signs. Single frames cannot validate gear engagement, fluid dynamics or light transport.

\paragraph{A test of prediction.}
Given only an aircraft image and a pose change, do the horizon, landmark parallax, window frame and attitude indicator agree with independent views from a fixed cockpit camera?

\clearpage
\section*{Data, tools and attribution}
\paragraph{Author contribution.}
For this study, Haoyu Qiu proposed a series of experiments for each editing request, using local errors to guide revisions to the denoising program. He directed the experiments and authorized changes to latents and intermediate activations. Coding assistants helped design the protocol, devised individual interventions and wrote the programs. The accompanying \texttt{method\_history.json} traces how the early trials led to the protocol in Section~\ref{sec:method}.

\paragraph{Data and code availability.}
The ancillary files include per-case scores, replay diagnostics and scripts to recompute the tables. Our \href{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing/tree/eb947e832236afda27a0a0ad62b6ff33cc47fc6b/inference}{GitHub repository at commit \texttt{eb947e8}} provides 64 recorded denoising programs for 26 cases, a local runner and review checks. The \href{https://qhy1919810.github.io/Unlocking-Precise-Image-Editing/}{project page} shows the edits alongside the inputs and instructions. OpenAI Codex assisted with analysis code, figure layout, source checking and manuscript preparation.

\paragraph{Image credits.}
Figures~\ref{fig:teaser}--\ref{fig:chain}, \ref{fig:failures}, \ref{fig:detail} and~\ref{fig:morepaired} use \href{https://huggingface.co/datasets/PaintBench/PaintBench}{PaintBench} examples by Xu et~al.~\cite{paintbench} (\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}) and VeriEdit-Bench graphics by Wang et~al.~\cite{veriedit} (\copyright~2026 the VeriEdit-Bench authors, \href{https://github.com/flare200020/VeriEdit-Bench/blob/main/LICENSE-DATA}{dataset terms}, \href{https://creativecommons.org/licenses/by-nc/4.0/}{CC BY-NC 4.0} for covered contributions). Figure~\ref{fig:verification} shows crops of \ce{} input 1187~\cite{c3edit} and our outputs B017 and B018. We created the inputs in Figures~\ref{fig:simulation} and~\ref{fig:gallery}. We shortened instructions and cropped, resized or compressed panels. Third-party rights remain with their owners.

\paragraph{Evaluation records.}
The public PaintBench test split is identified by dataset revision
\href{https://huggingface.co/datasets/PaintBench/PaintBench/tree/6cc83e1eb90d43ead6d8cea62705d15603ac7a15}{\texttt{6cc83e1eb90d}}.
For \ce{}, we use the original \href{https://huggingface.co/datasets/VisionXLab/C3-Edit/tree/291d92f3e9a030cd6e4235005441f77ff71dd28a}{dataset identifiers}~\cite{c3edit} and follow the \href{https://github.com/VisionXLab/C3-Edit/tree/93c392ff3b1c96a303323220c83a032af32c31b8/evaluation}{evaluation code at revision \texttt{93c392ff3b1c}}.
The analysis files list the local case identifiers, the benchmark mapping and the per-case scores. Checksums identify the native and selected outputs for both paired benchmarks.

\clearpage
\appendix
\section{Paired scores by task}\label{app:groups}
\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/groups.pdf}
\captionof{figure}{\textbf{Scores by group on the non-pilot subsets.} Squares mark the native run and circles the selected output. Each row has equal weight within its benchmark. The groups have different sample sizes and the two benchmarks use different metrics. We compute gains before rounding the group means.}\label{fig:groups}
\end{minipage}
\clearpage
\section{Geometry of the heart and triangle edits}\label{app:details}
\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/details.pdf}
\captionof{figure}{\textbf{Enlarged views of Figure~\ref{fig:teaser}b--c.} Each row shows the same field of view across all four columns. The reference comes from PaintBench and is used only for evaluation and display. Content grids differ in resolution. We align fields of view by their fractional coordinates and calculate the scores on the benchmark grid.}\label{fig:detail}
\end{minipage}

\paragraph{Measuring geometry.}
After removing padding we identify yellow pixels by $R,G\ge t$ and $B\le255-t$, with $t=220$ on an 8-bit scale. These measurements use native content pixels. Figure~\ref{fig:boundary} uses the benchmark grid.

\paragraph{Heart, translation problem 49.}
The program shifts features by about 18 latent cells, weights them by pooled yellow occupancy and fills the gap from a stripe below. A local loss compares source and decoded colors at positions 146 pixels apart. The log records 56 local decoder evaluations with backpropagation.

The source centroid starts at $x=636.283$. It moves $-0.138$ pixels in the native run and $+146.000$ in the selected output, 0.208 pixels from the continuous request. For $t\in\{180,220,245\}$ the selected shift ranges from 145.931 to 146.000 pixels. Even an uneven boundary can yield a precise centroid. The edit covers 3.24\% of the reference raster. The selected output scores 60.10\% threshold-averaged IoU and 7.03\% exact RGB IoU. Changes outside the heart also affect its boundary score.

\paragraph{Triangle, scaling problem 12.}
The program encodes a horizontally resampled source at the requested scale of 0.47. It blends these features with the original encoding using a spatial taper and steers the velocity toward that guide. The native output spans 429 columns and the selected output spans 92. The bounding-box center moves from 937 to 937.5 pixels horizontally. At $t=245$ the selected width falls to 90 pixels. The selected edit scores 71.55\% threshold-averaged IoU, 14.18\% exact RGB IoU and 70.48\% boundary $F_1$ at $\tau=5$, $r=1$.

\paragraph{Interpretation.}
Both programs use numerical instructions. Comparing them with conventional image processing could clarify when generative inference justifies its cost.

\clearpage
\section{Fine-grained review of complex instructions}\label{app:complex}

\paragraph{Search cost across all 73 scored requests.}
The agent made 1,351 additional attempts, averaging \textbf{18.51 per request} (median 16). Including one native run per request gives 1,424 attempts, or \textbf{19.51 per request}. Of the 1,351 extra attempts, 1,315 produced images and 36 did not. We exclude verification replays and count all attempts through stopping, even when the agent chose an earlier image.

\paragraph{When can the agent stop?}
The following rules apply to the 51 requests with itemized review (Algorithm~\ref{alg:review}). The budget starts after the native run. The agent may select a fully satisfactory image at any time. To stop with unresolved defects, it must document the defects, review, cost, choice of candidate and progress. The validator then applies the following rules.

\smallskip
\noindent\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}X@{}}
\toprule
Attempts & Evidence required when the selected image falls short of completion\\
\midrule
0--15 & Stopping with unresolved defects is disallowed.\\
16--30 & Only minor defects remain. No critical item is missing or uncertain and there is no critical error.\\
31--50 & For each of the last 15 valid revisions, cite a prior best image and explain why the revision made no material improvement. Exclude the native run and failed attempts from this window.\\
51--99 & To stop, explain why further work is unlikely to help. To continue, specify a problem, a plausible intervention and the expected benefit.\\
100 & Select a reviewed image. Record budget exhaustion if it falls short of completion.\\
\bottomrule
\end{tabularx}
\par\smallskip

\paragraph{Itemized review.}
The 51 requests with itemized records each had 12--25 requirements. The agent marked 19 complete and stopped 27 with minor defects and five after stagnation. In 13 cases it selected an earlier image.

\begin{center}
\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/review.pdf}
\captionof{figure}{\textbf{What a pass count leaves out.} The line counts the agent's passes across 20 checks for \ce{} item 1187. Four checks appear below (Table~\ref{tab:market}). The agent recorded 18 passes at both attempts 16 and 34. It was unsure about the glass spire at 16 and flagged a horn support at 34. At attempt 21 the GPU ran out of memory during input encoding, before denoising began. The gap marks an attempt with no output and no score.}\label{fig:review}
\end{minipage}
\end{center}

\paragraph{Why select attempt 18?}
The project page shows the \href{https://qhy1919810.github.io/Unlocking-Precise-Image-Editing/assets/c3-1187-input.png}{\textit{input}} and \href{https://qhy1919810.github.io/Unlocking-Precise-Image-Editing/assets/c3-1187-ours.png}{\textit{selected image}} for item 1187 and a \href{https://qhy1919810.github.io/Unlocking-Precise-Image-Editing/\#verification}{\textit{video}}. The \href{https://github.com/QHY1919810/Unlocking-Precise-Image-Editing/tree/eb947e832236afda27a0a0ad62b6ff33cc47fc6b/inference/benchmarks/c3_0049}{review records} show 15 valid revisions after \texttt{B018}. Attempt 21 consumed budget but yielded no image. Six later images tied the 19 passes at \texttt{B018}. With no material improvement by \texttt{B034}, the agent selected \texttt{B018} (Table~\ref{tab:market}). Table~\ref{tab:casechecks} gives the independent scores.

\clearpage
\subsection{From seven requested changes to twenty checks}\label{app:market}
Item 1187 asks for purple twilight, closed red umbrellas, brass gramophone horns, a glass spire, a magenta tablecloth, three glowing amethysts and a sign reading \textsf{FRESH POTIONS}. The agent checked each group of umbrellas separately and evaluated four aspects of the sign.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{The market checklist at five points in the experiment.} We condense the wording of all 20 requirements. B000 is the native output. The agent chose B018. The entries give the agent's recorded status for each requirement. P means pass, F means fail and U means uncertain.}\label{tab:market}
\small
\setlength{\tabcolsep}{3.9pt}\renewcommand{\arraystretch}{1.095}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xccccc@{}}
\toprule
ID & Requirement & B000 & B016 & B017 & \ar{B018} & B034\\
\midrule
r1 & Purple tone across sky, buildings, market and foreground & \textcolor{muted}{P} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r2 & Twilight lighting with plausible exposure and shadows & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
\addlinespace[2.6pt]
r3 & Both red umbrellas at left folded tightly in place & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r4 & All open red umbrellas in the distance folded in place & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r5 & Red umbrellas at right folded, white umbrella unchanged & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
\addlinespace[2.6pt]
r6 & Both speakers replaced, plausibly mounted and oriented & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textbf{F}\\
r7 & Vintage gramophone horn shapes & \textcolor{muted}{P} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r8 & Brass surfaces and reflections & \textcolor{muted}{P} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
\addlinespace[2.6pt]
r9 & Right spire alone turns to solid glass with refraction and highlights & \textbf{F} & \textbf{U} & \textbf{F} & \ar{P} & \textcolor{muted}{P}\\
r10 & Spire outline, position, tower, scaffolding and left tower preserved & \textbf{F} & \textcolor{muted}{P} & \textbf{F} & \ar{P} & \textcolor{muted}{P}\\
\addlinespace[2.6pt]
r11 & Front blue cloth turns vivid magenta and retains its shape and folds & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
\addlinespace[2.6pt]
r12 & Exactly three distinct crystals & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r13 & Large, translucent crystals resembling amethyst & \textcolor{muted}{P} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r14 & Each crystal glows and lights nearby objects & \textcolor{muted}{P} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r15 & All three among the oranges with plausible scale, contact and occlusion & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
\addlinespace[2.6pt]
r16 & Text only on the blank green sign, retaining its size, color and position & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r17 & Exact uppercase spelling of \textsf{FRESH POTIONS} & \textcolor{muted}{P} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r18 & Gothic typeface & \textbf{F} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
r19 & White, legible lettering & \textcolor{muted}{P} & \textcolor{muted}{P} & \textcolor{muted}{P} & \ar{P} & \textcolor{muted}{P}\\
\addlinespace[2.6pt]
r20 & Unrelated details, photographic style and overall coherence preserved & \textbf{F} & \textbf{F} & \textbf{F} & \ar{F} & \textbf{F}\\
\midrule
& \textbf{Requirements passed} & 7 & 18 & 17 & \ar{19} & 18\\
\bottomrule
\end{tabularx}
\end{minipage}
\end{center}

\paragraph{How the spire checks guided a revision.}
At \texttt{B016} the agent was unsure about the material (r9). At \texttt{B017} it judged both the material and the structure (r10) unsatisfactory. For \texttt{B018} the agent revised the prompt describing the glass and added a velocity correction localized to the spire. At step indices 11--27 the correction used a $5\times1$ vertical average of the predicted clean latent. The agent rechecked all 20 requirements. Both spire checks passed and all 17 earlier passes held. Several changes coincided, so the record cannot identify which change produced the improvement.

\paragraph{What remained unresolved?}
The only recorded failure in B018 was loss of background detail (r20). At B034 the agent also flagged a gap in the support for the right horn (r6). Independent evaluation of B018 accepted all seven requested changes and rated attribute preservation 4/5. These two assessments use different criteria.

\paragraph{Reproducing the table.}
Run \texttt{chain\_summary.py} to check all 34 totals against Figure~\ref{fig:review} and print the five columns above. The 680 recorded statuses omit free-form observations and separate doubt flags.

\clearpage
\subsection{Fine-grained verification of a glass spire}\label{app:spire}
The request for \ce{} item 1187 couples a change in material with a constraint on shape. The right spire should look like solid glass while keeping its silhouette. Figure~\ref{fig:verification} follows the agent from the failed checks in \texttt{B017} to the review of \texttt{B018} and the eventual choice of an image.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/verification.pdf}
\captionof{figure}{\textbf{How two failed checks guided a program revision.} The three crops show the same $104\times200$ region of the input and two separate runs. Arrows mark the tip and the glass surface. The agent rechecked all 20 requirements in Table~\ref{tab:market}. The 17 earlier passes held. The validator checks the record, while the agent judges the image. The \href{https://qhy1919810.github.io/Unlocking-Precise-Image-Editing/\#verification}{\textit{34-second animation}} shows the full scene.}\label{fig:verification}
\end{minipage}
\par\smallskip
\paragraph{Why the search continued.}
The agent still saw a loss of facial detail outside the requested edits (r20). Of the next 16 attempts, 15 produced images and one produced none (Figure~\ref{fig:review}). The agent documented why none of these images materially improved on the earlier choice. The independent evaluator assessed the seven requested changes and rated attribute preservation only after the agent locked \texttt{B018} (Table~\ref{tab:casechecks}).

\clearpage
\section{Instruction checks and preservation on seven edits}\label{app:examples}
On the shield edit, the evaluator accepted all five changes but gave preservation only 2 out of 5. On the traffic edit, it accepted two of four changes and gave preservation the maximum score. These two outcomes illustrate why we report instruction satisfaction and preservation separately.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Seven of the 51 later \ce{} cases.} We chose these examples after scoring. The agent reviewed the native and selected outputs. The independent evaluator scored only the selected output. ISR is the percentage of instruction checks passed. TAP rates preservation on a five-point scale.}\label{tab:casechecks}
\centering\small\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rllcrrrrr@{}}
\toprule
& & & & \multicolumn{2}{c}{Agent checklist} & \multicolumn{3}{c}{Independent evaluation}\\
\cmidrule(lr){5-6}\cmidrule(l){7-9}
ID & Subject & Tier & Run & Native & Selected & Passed & ISR (\%) & TAP\\
\midrule
1187 & Market & Extreme & \texttt{B018} & 7/20 & 19/20 & 7/7 & 100.00 & 4/5\\
737 & Beetle & Hard & \texttt{B010} & 9/20 & 20/20 & 6/6 & 100.00 & 5/5\\
688 & Car & Hard & \texttt{B016} & 9/16 & 15/16 & 6/6 & 100.00 & 4/5\\
747 & Fountain & Hard & \texttt{B016} & 7/21 & 19/21 & 5/5 & 100.00 & 3/5\\
676 & Shields & Hard & \texttt{B005} & 12/18 & 18/18 & 5/5 & 100.00 & 2/5\\
\addlinespace[3pt]
1074 & Tower & Extreme & \texttt{B010} & 9/20 & 20/20 & 5/6 & 83.33 & 2/5\\
902 & Traffic & Hard & \texttt{B017} & 8/15 & 14/15 & 2/4 & 50.00 & 5/5\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\subsection{What a complete instruction score can miss}
The first five edits in Table~\ref{tab:casechecks} passed every independent instruction check. Their preservation scores ranged from 2 to 5. The evaluator gave the Beetle (737) the highest preservation rating after changes to its paint, trim and license plate. On a second car (688), it flagged thicker grille slats even though it accepted all six requested changes. Item 688 was also a public benchmark example.

For the fountain (747), the evaluator accepted the new centerpiece, ice spikes, drones, glass paving and storefront sign. The building behind the fountain also changed from yellow to teal. For the shields (676), the evaluator accepted both new shields and the change of setting but flagged a change in one fighter's pose and a missing weapon.

\subsection{Where the agent and independent evaluator disagree}
The two checklists differ in scope and length. On the tower (1074), the agent marked all 20 requirements as satisfied. The independent evaluator accepted five of six instructions. It could not locate the red boat at the specified roundabout. On the traffic scene (902), the agent passed 14 of 15 checks. The evaluator accepted the cargo box and glass roof, but it flagged the beige lower half of the bus and counted seven cranes without the requested V formation.

\subsection{Why the market edit stopped at an earlier revision}
For item 1187, the native run left red umbrellas open. The agent followed the same 20 requirements across 34 valid images. The agent's checklist rose from 7/20 on that run to 13/20 at attempt 7 and 19/20 at attempt 18 (Figure~\ref{fig:review}). At attempt 34 the agent flagged a gap in the support for the right horn and scored the result 18/20. It kept attempt 18 despite some loss of background detail.

The independent evaluator accepted all seven changes, including the brass horns, closed umbrellas and white lettering on the green sign. Yet it found that lettering on boxes had become illegible. Preserving existing text and editing the requested sign were separate challenges. The preservation rating was 4/5. The file \texttt{example\_operations.csv} lists each instruction check and its outcome for all seven cases.

\clearpage
\section{Additional paired examples}\label{app:structured}
We chose one example each of ordering, translation and construction. The displayed native and selected images are the ones scored on each input. The arrow case illustrates the program in Section~\ref{sec:method}. The other two edits show large gains on simple shapes.

\begin{center}
\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/morepaired.pdf}
\captionof{figure}{\textbf{Measurements on the same inputs.} (a) The ordering program moves three blocks of latent features. The low final IoU reflects the sensitivity of this metric to background errors. (b) The tree illustrates a translation behind two other shapes. (c) The required circle extends beyond the image boundary. Scores use the entire benchmark grid regardless of the displayed crop. These cases illustrate specific mechanisms and were chosen after scoring.}\label{fig:morepaired}
\end{minipage}
\end{center}

\clearpage
\section{Edits on synthetic scenes}\label{app:scenes}
\subsection{Flight, mechanical motion and a flood front}\label{app:motion}
Each of our seven synthetic examples below pairs a specific scene change with a request to improve image quality. We abridge the requests for display. On the three benchmarks, we follow the original instructions without adding an enhancement requirement. Section~\ref{sec:simulation} discusses the physical constraints.

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/simulation.pdf}
\captionof{figure}{\textbf{Four edits with motion or position constraints.} The helicopter image is a reviewed intermediate result (\texttt{AN182}). We exclude all four examples from benchmark scores.}\label{fig:simulation}
\end{minipage}
\clearpage
\subsection{Lighting and consistency across views}
All three requests include image quality enhancement. The hangar and street scenes require selective lighting. The chess scene requires the same move on a board and a screen.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/gallery.pdf}
\captionof{figure}{\textbf{Selective lighting and a shared board state.} The first two edits change illumination while retaining the scene layout. In the last row, the live display and physical board show the same game from different viewpoints. We exclude all three examples from the benchmarks.}\label{fig:gallery}
\end{minipage}
\par\smallskip
\paragraph{What to inspect.}
In the hangar, compare the wing edges with the metal surfaces near the work lights. In Kowloon, check both the signs that should light up and those that should stay dark. For chess, locate b1 and c3 independently in each view and check whether the knight moved between them without displacing other pieces.

\end{document}